\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Spherical generation and diagonal BPS invariants for the Markov quiver},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathcal S}
\newcommand{\M}{\mathfrak M}
\newcommand{\marg}{\mathrm{marg}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\Wm}{W_{\marg}}
\newcommand{\Wg}{W_{\gen}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\mathbf d}
\newcommand{\ee}{\mathbf e}
\newcommand{\ssmark}{\zeta\text{-}\mathrm{ss}}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\newcommand{\bk}[2]{\langle #1,#2\rangle}
\date{}
\author{Yexu Xing}
\title{Spherical generation and diagonal BPS invariants\\for the Markov quiver}
\begin{document}
\maketitle
\begin{abstract}
We compare the critical cohomological Hall algebras (CoHAs) of the marginal and generic cubics on the Markov quiver, using all representations. For either cubic, the degree-zero diagonal subalgebra is a polynomial algebra on one indecomposable class in dimension $2\delta$, where $\delta=(1,1,1)$. Every positive power lies outside the spherical subalgebra. This answers a question of Davison and rules out a bigraded interpretation of a proposed product decomposition. We show that the generic CoHA is noncanonically isomorphic, as a bigraded vector space, to the marginal CoHA tensored with an exterior algebra. The corresponding refined Bogomolny--Prasad--Sommerfield (BPS) invariants differ only at $\delta$. For every generic stability, their values at $\delta$ are $1$ and $2$ for the marginal and generic cubics, respectively. Both invariants equal $-q^{-1/2}$ at $2\delta$ and vanish at $n\delta$ for $n\geq3$. We compute semistable critical cohomology on the diagonal by dimensional reduction to the stack of square-zero matrices.
\end{abstract}

\section{The Markov quiver and the main results}\label{sec:intro}

The marginal and generic cubic potentials on the Markov quiver give different critical cohomological Hall algebras already in dimension vector~$(1,1,1)$. Davison found a nonspherical class for the generic cubic in this dimension~\cite[Proposition 3.2 and \S3.2]{Markov}. For the marginal cubic he reported spherical generation in the same dimension and asked whether it persists in higher dimensions~\cite[\S3.3, after the proof of Proposition 3.4]{Markov}. We show that it fails at~$(2,2,2)$. The obstruction is a degree-zero class that cannot be expressed as a sum of products of classes of smaller dimension.

The comparison of the two algebras also leads to a calculation of refined BPS invariants. An exterior factor determines the difference between the invariants for the two potentials. To determine their individual values on the diagonal, we use semistability to identify the three vertex spaces. The remaining calculation depends only on the ranks of square-zero endomorphisms.

\paragraph{The quiver and the potentials.}
We work over~$\CC$ and use complex dimensions and rational cohomology in the classical topology. Write~$\NN=\{0,1,\ldots\}$. The Markov quiver~$Q$ has arrows
\begin{equation*}
 a_i\colon 1\longrightarrow 2,\qquad b_i\colon 2\longrightarrow 3,\qquad c_i\colon 3\longrightarrow 1\qquad (i=1,2)\,.
\end{equation*}
We compose paths from right to left. A polynomial potential is a finite linear combination of cycles modulo cyclic rotation. We study the two cubics
\begin{equation}\label{eq:potentials}
 \Wm=c_1b_1a_2+c_1b_2a_1+c_2b_1a_1\,,\qquad
 \Wg=c_1b_1a_1+c_2b_2a_2\,.
\end{equation}
For~$\dd=(a,b,c)\in\NN^3$, put~$|\dd|=a+b+c$. Let~$U=\CC^a$, $V=\CC^b$ and~$T=\CC^c$. A point of the representation space~$X_{\dd}$ is a tuple
\begin{equation*}
 A_i\colon U\to V,\qquad B_i\colon V\to T,\qquad C_i\colon T\to U\qquad (i=1,2)\,.
\end{equation*}
For a group~$G$ acting on~$S$, write~$[S/G]$ for the quotient stack and~$BG=[\mathrm{pt}/G]$. We take ordinary equivariant cohomology in the Borel model. In particular, set
\begin{equation*}
 G_\dd=\GL(U)\times\GL(V)\times\GL(T)\,,\qquad
 \M_\dd=[X_\dd/G_\dd]\,.
\end{equation*}
Here~$(g_1,g_2,g_3)$ sends the map~$M$ of an arrow~$i\to j$ to~$g_j M g_i^{-1}$. We use all representations, with no nilpotence condition. Taking traces of the evaluated cycles defines~$f_W=\Tr(W)$ on~$X_\dd$ and on~$\M_\dd$.

\paragraph{Grading and multiplication.}
Write~$\ee_i$ for the standard basis vectors and put~$\delta=(1,1,1)$. We call~$\dd$ diagonal if~$\dd\in\NN\delta$. Following Davison's published convention~\cite[\S1.1, (1.1)]{Markov}, for~$\dd=(d_i)_{i=1}^3$ and~$\ee=(e_i)_{i=1}^3$ in~$\ZZ^3$ set
\begin{equation*}
 \chi(\dd,\ee)=\sum_{i=1}^3 d_i e_i-2(d_2e_1+d_3e_2+d_1e_3)\,,\qquad
 \bk{\dd}{\ee}=\chi(\dd,\ee)-\chi(\ee,\dd)\,.
\end{equation*}
In particular
\begin{equation}\label{eq:euler}
 \bk{\dd}{\ee}=2\det(\dd,\ee,\delta)\,,\qquad
 \bk{\dd}{\delta}=0\,.
\end{equation}
For a complex of sheaves~$K$ we use~$K[n]^j=K^{j+n}$. If~$\iota$ includes the zero fibre of a function~$f$ and~$R\Psi_f$ denotes nearby cycles, our vanishing cycles fit into the triangle
\begin{equation*}
 \varphi_f K\longrightarrow\iota^*K\longrightarrow R\Psi_f K\longrightarrow(\varphi_f K)[1]\,.
\end{equation*}
We extend~$\varphi_f K$ by zero to the ambient space. In particular~$\varphi_0\QQ=\QQ$. For~$W$ in~\eqref{eq:potentials} or~$W=0$, the critical cohomological Hall algebra (CoHA) is defined using hypercohomology~$\mathbb H$ by
\begin{equation}\label{eq:coha}
 \HH_W=\bigoplus_{\dd\in\NN^3,\,j\in\ZZ}\HH^j_{W,\dd}\,,\qquad
 \HH^j_{W,\dd}=\mathbb H^j\bigl(\M_{\dd},\varphi_{f_W}\QQ[-\chi(\dd,\dd)]\bigr)\,.
\end{equation}
Write~$\HH_{W,\dd}=\bigoplus_{j\in\ZZ}\HH^j_{W,\dd}$. The two gradings record dimension vector and cohomological degree. For~$\dd,\ee\in\NN^3$ the middle stack in
\begin{equation*}
 \M_{\dd}\times\M_{\ee}\xleftarrow{\ p\ }\mathfrak E_{\dd,\ee}\xrightarrow{\ \pi\ }\M_{\dd+\ee}
\end{equation*} parametrizes exact sequences~$0\to L\to M\to N\to0$ with dimension vectors~$\dd$ for~$L$ and~$\ee$ for~$N$. The maps record~$(L,N)$ and~$M$, respectively. The map~$p$ is smooth, since the off-diagonal blocks of the arrows are free and one quotients by changes of splitting. The map~$\pi$ is proper since the subrepresentation condition is closed in a product of Grassmannians over the space of representations.

In adapted bases all arrow maps are block triangular, so~$f_W(M)=f_W(L)+f_W(N)$. The associative Kontsevich--Soibelman product~$\circ$ takes the subobject first. It uses the Thom--Sebastiani map, smooth pullback along~$p$ and the proper Gysin map along~$\pi$ with vanishing cycles~\cite[\S\S2.2, 7.1, 7.6]{KS}, \cite[\S\S5.1--5.2, (77)--(81)]{DM}. In our convention
\begin{equation}\label{eq:product}
 \HH^i_{W,\dd}\circ\HH^j_{W,\ee}\ \subseteq\
 \HH^{i+j+\bk{\dd}{\ee}}_{W,\dd+\ee}\,.
\end{equation}
Indeed, for fixed subspaces the vanishing blocks impose~$\sum_{i\to j}d_i e_j$ independent equations, counting parallel arrows separately. Varying the subspaces adds~$\sum_i d_i e_i$ parameters. Thus the unshifted Gysin map changes degree by~$-2\chi(\ee,\dd)$. The shifts add~$\chi(\dd,\ee)+\chi(\ee,\dd)$, giving~\eqref{eq:product}.

The zero representation gives the unit in~$\HH_{W,0}=\QQ$. The spherical subalgebra~$\SSS_W$ is the span of the unit and all finite words in the vertex spaces~$\HH_{W,\ee_i}$, $1\leq i\leq3$. We say that~$\HH_W$ is spherically generated in dimension~$\dd$ if~$\SSS_W\cap\HH_{W,\dd}=\HH_{W,\dd}$. We use~$\SSS_Q=\SSS_0$ for the spherical shuffle algebra of the zero potential, as in~\cite[\S3.1]{Markov}. Thus~$\SSS^j_{W,\dd}=\SSS_W\cap\HH^j_{W,\dd}$, and~$\SSS^j_{Q,\dd}=\SSS^j_{0,\dd}$.\par
\paragraph{The first nonzero group.}
For~$\dd=(a,b,c)$ put
\begin{equation*}
 P=|\dd|,\qquad \eta=\max\{0,a-b-c,b-c-a,c-a-b\}\,.
\end{equation*}
Call~$\dd$ a triangle if~$\eta=0$, allowing degeneracy. Its parity is that of its perimeter~$P$.

\begin{theorem}\label{thm:first}
For every~$\dd\in\NN^3$, the least~$j$ with~$\HH^j_{W,\dd}\ne0$ is the same for both potentials in~\eqref{eq:potentials}. Denote it by~$\nu$. Then
\begin{equation*}
 \bigl(\nu,\dim\HH^\nu_{\Wm,\dd},\dim\HH^\nu_{\Wg,\dd}\bigr)=
 \begin{cases}
 (\eta^2,1,1)&\text{if }\eta>0\,,\\
 (0,1,1)&\text{if }\dd\text{ is an even triangle}\,,\\
 (1,3,4)&\text{if }\dd\text{ is an odd triangle}\,.
 \end{cases}
\end{equation*}
For~$\Wg$, the simultaneous exchange of indices~$1$ and~$2$ on the three pairs of arrows fixes every degree-zero class.
\end{theorem}

Sections~\ref{sec:cut} and~\ref{sec:ranks} prove Theorem~\ref{thm:first}. Both CoHAs are concentrated in nonnegative degrees. The bound in off-diagonal dimensions matters because two such vectors can sum to a multiple of~$\delta$.
\paragraph{Spherical generation and indecomposables.}
For~$W$ in~\eqref{eq:potentials}, let~$I_W=\bigoplus_{\dd\ne0}\HH_{W,\dd}$ be the augmentation ideal. The space of indecomposables is~$I_W/I_W^2$, where~$I_W^2$ is the linear span of products of two elements of~$I_W$. By~\eqref{eq:product}, products of homogeneous elements are homogeneous, so~$I_W^2$ and the quotient inherit both gradings.

\begin{theorem}\label{thm:hall}
For either potential~$W$ in~\eqref{eq:potentials} and every integer~$m\geq1$,
\begin{equation*}
 \dim\HH^0_{W,2m\delta}=1\,,\qquad \SSS^0_{W,2m\delta}=0\,.
\end{equation*}
For~$m=1$ the quotient map induces an isomorphism
\begin{equation*}
 \HH^0_{W,2\delta}\xrightarrow{\ \sim\ }(I_W/I_W^2)^0_{2\delta}\,.
\end{equation*}
\end{theorem}

Theorem~\ref{thm:hall}, proved in Section~\ref{sec:hall}, answers Davison's question for~$\Wm$. For~$\Wg$ the arrow exchange fixes the vertex spaces pointwise and respects the product~\cite[\S3.2]{Markov}. By Theorem~\ref{thm:first} the degree-zero line is invariant as well. Hence even the invariant subalgebra is not spherically generated.

\paragraph{The proposed exterior factor.}
Let~$\tau$ denote the simultaneous exchange of arrow indices for~$\Wg$. The anti-invariant subspace of~$\HH^1_{\Wg,\delta}$ is a line, as we also see in Example~\ref{ex:diagonal}. Choose a nonzero vector~$D$ on it. Following the description in~\cite[\S3.2]{Markov}, we associate a symbol~$u^nD$ to each~$n\in\NN$. The notation refers to cup product by a degree-two determinant class. For definiteness one may take~$u=c_1(\det(\mathcal U_1\oplus\mathcal U_2\oplus\mathcal U_3))$, where~$\mathcal U_i$ is the universal vertex line on~$\M_\delta$. Only the degrees of the symbols enter our argument.

Davison~\cite[\S3.2, final paragraph]{Markov} records Gaiotto's suggestion of a product decomposition. We test its interpretation as a tensor product of bigraded vector spaces. Set
\begin{equation*}
 \mathcal A=\Lambda_{\QQ}\left(\bigoplus_{n\geq0}\QQ\,u^nD\right)\,,\qquad
 \deg(u^nD)=(\delta,1+2n)\,.
\end{equation*}
Here~$\Lambda_{\QQ}$ denotes the exterior algebra on the indicated symbols. We add both degrees on wedge and tensor products. The skew correction in the tensor convention of~\cite[\S2.4, (2.7)]{GGL} also vanishes in this comparison, since every exterior monomial has dimension vector~$k\delta$ and~\eqref{eq:euler} applies.

\begin{theorem}\label{thm:split}
For the cubic~$\Wg$ in~\eqref{eq:potentials}, there is no isomorphism preserving both gradings between the vector spaces
\begin{equation*}
 \HH_{\Wg}\qquad\text{and}\qquad \SSS_Q\otimes_{\QQ}\mathcal A\,.
\end{equation*}
In dimension vector~$2\delta$ and degree zero the first space has dimension one and the second has dimension zero.
\end{theorem}

Section~\ref{sec:split} proves this by computing in~$\SSS_Q$ itself. The obstruction thus applies without any comparison map from the critical CoHA to the shuffle algebra.
\paragraph{The Hilbert series.}
Theorem~\ref{thm:hall} suggests replacing~$\SSS_Q$ by~$\HH_{\Wm}$, which supplies the missing line in bidegree~$(2\delta,0)$. We show that this replacement gives the correct dimension in every bidegree.

For either cubic in~\eqref{eq:potentials}, let~$t$ be a formal variable and set
\begin{equation*}
 P_{W,\dd}(t)=\sum_{j\geq0}\dim\HH^j_{W,\dd}\,t^j\,,\qquad
 D_n=D_n(t)=\prod_{i=1}^n(1-t^{2i})\quad(n\in\NN)\,,\qquad D_0=1\,.
\end{equation*}
By Theorem~\ref{thm:first} this series includes every degree. For~$\dd=(a,b,c)$ and integers~$r,s$ put
\begin{equation*}
 F_{\dd}(r,s)=\tfrac12\bigl((a+b-c-2r)^2+(b+c-a-2s)^2\bigr)\,.
\end{equation*}

\begin{theorem}\label{thm:factor}
For every~$\dd=(a,b,c)\in\NN^3$ the two series satisfy
\begin{align}
 P_{\Wm,\dd}(t)
 &=\sum_{\substack{0\leq r\leq a,\ 0\leq s\leq c\\ r+s\leq b}}
 \frac{t^{F_{\dd}(r,s)}}{D_{a-r}D_rD_{b-r-s}D_sD_{c-s}}\,,\label{eq:margseries}\\
 P_{\Wg,\dd}(t)
 &=\sum_{k=0}^{\min(a,b,c)}\frac{t^{k^2}}{D_k}\,P_{\Wm,\dd-k\delta}(t)\,.\label{eq:convolution}
\end{align}
In particular, there is a noncanonical isomorphism of bigraded rational vector spaces
\begin{equation*}
 \HH_{\Wg}\cong\HH_{\Wm}\otimes_{\QQ}\mathcal A\,.
\end{equation*}
\end{theorem}

The proof in Section~\ref{sec:series} compares graded dimensions. It gives no preferred map between the CoHAs and leaves compatibility with Hall multiplication open.

\paragraph{Refined BPS invariants.}
We use ordinary cohomological degrees as in the published version of~\cite[\S1.1, Remark 1.1 and (1.2)--(1.4)]{Markov}. Let~$y=q^{1/2}$ be formal. The completed positive part of the quantum torus consists of all sums~$\sum_{\dd\in\NN^3}c_{\dd}(y)X^\dd$ with~$c_{\dd}(y)\in\ZZ((y))$. We use the multiplication and partition functions
\begin{equation}\label{eq:torus}
 X^\dd X^\ee=(-y)^{\bk{\dd}{\ee}}X^{\dd+\ee}\,,\qquad
 \mathcal Z_W=\sum_{\dd\in\NN^3} P_{W,\dd}(-y)X^\dd\qquad(W=\Wm,\Wg)\,.
\end{equation}
Products are interpreted first up to any fixed total dimension~$|\dd|$ and then coefficientwise in~$y$.

For~$\zeta\in\mathbb R^3$, define~$\mu(\dd)=\zeta\cdot\dd/|\dd|$ for~$\dd\in\NN^3\setminus\{0\}$. We call~$\zeta$ generic if
\begin{equation*}
 \mu(\dd)=\mu(\ee)\quad\Longrightarrow\quad\bk{\dd}{\ee}=0
 \qquad(\dd,\ee\ne0)\,.
\end{equation*}
We allow real weights, as in the example in~\cite[\S2.2]{Markov}. Lemma~\ref{lem:weights} explains why rational weights cannot satisfy this condition in all dimensions.

Fix a generic~$\zeta$. For each slope~$\lambda$ put~$\Gamma_\lambda=\{\dd\in\NN^3\setminus\{0\}\mid\mu(\dd)=\lambda\}$. Multiplication on this slope is untwisted. For integers~$a_{\dd,j}$ vanishing for~$j\ll0$ at each~$\dd$, the plethystic exponential is
\begin{equation*}
 \Exp\left(\sum_{\dd\in\Gamma_\lambda,\,j\in\ZZ}a_{\dd,j}y^jX^\dd\right)
 =\prod_{\dd\in\Gamma_\lambda,\,j\in\ZZ}(1-y^jX^\dd)^{-a_{\dd,j}}\,.
\end{equation*}
Factor~$\mathcal Z_W$ in decreasing order of the slopes attained by nonzero dimension vectors. Each factor has constant term one and all other terms supported on its slope. The refined BPS invariants~$\Omega^\zeta_{W,\dd}\in\ZZ[y^{\pm1}]$ are defined by
\begin{equation}\label{eq:pleth}
 \mathcal Z_W=\prod_{\lambda}^{\searrow}\mathcal Z^\zeta_{W,\lambda}\,,\qquad
 \mathcal Z^\zeta_{W,\lambda}=\Exp\left(\frac{-y}{1-y^2}
 \sum_{\dd\in\Gamma_\lambda}\Omega^\zeta_{W,\dd}X^\dd\right).
\end{equation}

\begin{theorem}\label{thm:bps}
For every generic~$\zeta\in\mathbb R^3$ and every~$\dd\in\NN^3\setminus\{0\}$,
\begin{equation*}
 \Omega^\zeta_{\Wg,\dd}-\Omega^\zeta_{\Wm,\dd}=
 \begin{cases}
 1&\text{if }\dd=\delta\,,\\
 0&\text{otherwise}\,.
 \end{cases}
\end{equation*}
\end{theorem}

Section~\ref{sec:bps} deduces Theorem~\ref{thm:bps} from the exterior factor in Theorem~\ref{thm:factor}. The difference of the two families leaves open their common values at higher multiples of~$\delta$. We compute these values by restricting the marginal trace function to a suitable open set.

\begin{theorem}\label{thm:diagonal}
For every generic~$\zeta\in\mathbb R^3$, the refined BPS invariants of the two cubics in~\eqref{eq:potentials} on the positive diagonal are given by
\begin{equation*}
 \begin{array}{ccc}
 \toprule
 \dd & \Omega^\zeta_{\Wm,\dd} & \Omega^\zeta_{\Wg,\dd}\\
 \midrule
 \delta & 1 & 2\\
 2\delta & -y^{-1} & -y^{-1}\\
 n\delta\ (n\geq3)&0&0\\
 \bottomrule
 \end{array}
\end{equation*}
\end{theorem}

Davison discusses independence of the potential off the diagonal in~\cite[\S2.2, before Proposition 2.3]{Markov} and obtains the first row for his chosen stability in~\cite[Proposition 3.4]{Markov}. Section~\ref{sec:diagonal} proves Theorem~\ref{thm:diagonal} and uses the second row to show that the lines in Theorem~\ref{thm:hall} are spanned by successive Hall powers of a single class (Corollary~\ref{cor:powers}).

\paragraph{The central series.}
In their analysis of the Markov quiver, denoted there by~$Q_3$, Kontsevich and Soibelman observed that the mutation equations leave a multiplicative ambiguity of the form
\begin{equation*}
 1+\sum_{n\geq1}a_n X^{n\delta}\,,\qquad a_n\in\QQ(q^{1/2})\,,
\end{equation*}
in the centre of the quantum torus~\cite[\S8.4, pp.~140--141]{KS08}. For the two cubics, the proof of Theorem~\ref{thm:bps} gives the ratio of the partition functions in~\eqref{eq:central}. Theorem~\ref{thm:diagonal} determines the two slope factors separately in the cohomological normalization~\eqref{eq:pleth}.

Mou's comparison of the stability and cluster scattering diagrams for the Markov quiver allows a central wall perpendicular to~$\delta$~\cite[Example 5.15 and Proposition 5.16]{Mou}. That construction uses the completed Jacobi algebra~\cite[\S3.3]{Mou}. The distinction from all representations is visible already at~$\delta$. For~$\Wm$, take~$A_2=B_2=C_2=1$ and all other maps zero. Every first derivative of the trace vanishes, since each cubic monomial contains two arrows with index one. The representation is simple because the three nonzero arrows form a cycle. Yet~$1-c_2b_2a_2$ acts noninvertibly, whereas in the arrow-adic completion it has a geometric series inverse.

\paragraph{Scope and method.}
The two cubics in~\eqref{eq:potentials} represent types~(4) and~(5) of~\cite[Lemma 2.1]{Markov}. These types also allow terms of length at least six. The note added to version~3 of Gaiotto, Grygoryev and Li~\cite[\S2.1]{GGL} discusses spherical generation for a potential of type~(4) and an exterior factor for type~(5). We treat precisely the displayed cubics and the exterior generators specified above. Whether some other potential gives spherical generation remains open here.

We use the same cut as in Davison's calculation at~$\delta$~\cite[Lemma 3.3]{Markov}. For the marginal cubic the reduced equations describe a complex together with an infinitesimal variation. For the generic cubic they describe two independent complexes. Treisman's results on jets~\cite[Theorem B and Proposition 4.2]{Tre} give the largest dimension and the number of components attaining it. We compute the degree of each rank stratum to track the cohomological shift. For the full Hilbert series we pair the first map of one complex with the second map of the other. Summing over the rank of their composite produces the exterior factor.

\section{Dimensional reduction and top cohomology}\label{sec:cut}

The trace is linear in the two maps from~$T$ to~$U$. Removing these maps turns a question about the first nonzero cohomology group into a count of components of largest dimension. The shift depends on the number of scalar coordinates removed.

\paragraph{The two zero schemes.}
For maps~$A\colon U\to V$ and~$B\colon V\to T$ define the scheme of complexes
\begin{equation*}
 Y=\{(A,B)\in\Hom(U,V)\times\Hom(V,T)\mid BA=0\}\,,
\end{equation*}
with equations the entries of~$BA$. Each term of either potential contains exactly one of~$c_1,c_2$, so these arrows form a cut. Write~$Z_W$ for the common zero scheme of the coefficients of~$C_1,C_2$ in~$f_W$. The trace pairing between~$\Hom(T,U)$ and~$\Hom(U,T)$ is perfect. Setting~$(A,B)=(A_1,B_1)$ and~$(A',B')=(A_2,B_2)$ gives
\begin{align}
 Z_{\Wm}&=\{(A,B,A',B')\mid BA=0,\ BA'+B'A=0\}=J_1(Y)\,,\label{eq:jet}\\
 Z_{\Wg}&=\{(A,B,A',B')\mid BA=0,\ B'A'=0\}=Y\times Y\,.\label{eq:square}
\end{align}
The first jet scheme~$J_1(Y)$ parametrizes solutions over the dual numbers. Its projection to~$Y$ takes the constant terms~$(A,B)$. Indeed, substituting~$A+\epsilon A'$ and~$B+\epsilon B'$ into the defining equations modulo~$\epsilon^2$ gives precisely~\eqref{eq:jet}, over any commutative~$\CC$-algebra. In~\eqref{eq:square} a single group~$G_{\dd}$ acts on both factors by simultaneous change of basis.

The scheme structure matters when forming the jet. For dimensions, components, rank strata and rational cohomology we subsequently use the underlying reduced spaces. For example, in dimension~$\delta$ on the open set~$A'B'\ne0$, eliminating the scalar~$B$ from~\eqref{eq:jet} gives~$A^2=0$. This double structure contributes only one orientation class.

\begin{lemma}\label{lem:top}
For either potential in~\eqref{eq:potentials} and every~$\dd=(a,b,c)\in\NN^3$, write
\begin{equation*}
 g=\dim G_{\dd}=a^2+b^2+c^2,\qquad L=g+2(ab+bc-ac),\qquad h=\dim Z_W\,.
\end{equation*}
Then~$\HH^j_{W,\dd}=0$ for~$j<L-2h$. In degree~$L-2h$ there is one basis vector for each irreducible component of~$Z_W$ of dimension~$h$. For~$\Wg$, the involution exchanging the arrow indices acts on this basis by interchanging the two factors in~\eqref{eq:square}.
\end{lemma}

\begin{proof}
The cut vector space has complex dimension~$\ell=2ac$. Duality on the smooth stack~$\M_{\dd}$ and equivariant dimensional reduction give, with~$H_c$ denoting compactly supported cohomology and~$*$ the rational dual,
\begin{equation}\label{eq:reduction}
 \HH^j_{W,\dd}
 \cong H_c^{-\chi(\dd,\dd)-j}(\M_{\dd},\varphi_{f_W}\QQ)^*
 \cong H_c^{-\chi(\dd,\dd)-2\ell-j}([Z_W/G_{\dd}],\QQ)^*\,.
\end{equation}
For the first isomorphism, let~$d_X=-\chi(\dd,\dd)=\dim\M_\dd$. The shifted complex~$\varphi_{f_W}\QQ[d_X]$ on this smooth stack is Verdier self-dual~\cite[Remark 2.1, (18)]{Cut}. Its ordinary degree~$j$ pairs with compactly supported degree~$-j$, which is degree~$d_X-j$ before shifting. For the second isomorphism apply~\cite[Corollary A.9 and Theorem A.11]{Cut}. The condition of taking all representations is closed under subobjects, quotients and extensions, and is independent of the cut coordinates. This verifies Assumptions 3.1 and A.10 there. The function has weight one under dilation of the cut coordinates. At a critical point its fibre derivatives vanish, so every coefficient of this linear function vanishes and its value is zero. Each cut coordinate contributes a shift of~$[-2]$ on compact supports, by the convention of~\cite[(13)]{Cut}. In particular, for~$\delta$ the total shift is~$[-4]$. This corrects the~$[-2]$ in the reduction display in the proof of~\cite[Lemma 3.3]{Markov} and agrees with the series in its statement.

For clarity, we spell out the compact-support convention in~\eqref{eq:reduction}. Let~$l=|\dd|$ and let~$F_N$ be the space of injections~$\CC^l\hookrightarrow\CC^N$ for~$N\geq l$, with~$G_\dd$ acting by inverse precomposition. Put~$t_N=Nl$. For a locally closed invariant subset~$S$ of the four-arrow space, set~$S_N=(S\times F_N)/G_\dd$. The quotient exists since~$F_N$ is the product of the three frame bundles over the locus of triples of subspaces of dimensions~$a,b,c$ in direct sum. Applying~\cite[\S2.4, (30)]{Cut} with zero function on the smooth four-arrow space gives, for fixed~$k$ and large~$N$,
\begin{equation}\label{eq:frames}
 H_c^k([S/G_\dd],\QQ)\cong H_c^{k+2t_N}(S_N,\QQ)\,.
\end{equation}
In particular~$S$ need not be smooth. To see stability, the locus in~$S_{N+1}$ where the first~$N$ rows of the frame have full rank is a vector bundle of rank~$l$ over~$S_N$. For~$l>0$ the complement has codimension at least~$N-l+1$ by the rank condition. Its dimension is therefore at most~$\dim S+t_{N+1}-g-(N-l+1)$. Its compactly supported cohomology in degrees~$k+2t_{N+1}$ and~$k+2t_{N+1}-1$ vanishes for large~$N$. Excision and the Thom isomorphism give stability, and for~$l=0$ no approximation is needed.

For~$S=Z_W$ the quotient has dimension~$h+t_N-g$. Since~$G_\dd$ is connected, it preserves each component of~$Z_W$. The product of a component with the irreducible space~$F_N$ is therefore saturated and has irreducible image. These images are precisely the components of the quotient, with all dimensions increased by~$t_N-g$.

For a complex variety of dimension~$n$, remove the smaller components, the singular loci of the reduced top components and all pairwise intersections. The complement of the resulting smooth open set has dimension at most~$n-1$. By the exact sequence for compact supports and Poincar\'e duality on the smooth pieces, there is no cohomology above~$2n$ and the group in degree~$2n$ has one orientation line for each top component. The vanishing used for the complement follows inductively by the same argument. Thus the top stack degree is~$2(h-g)$. Solving~$-\chi(\dd,\dd)-2\ell-j=2(h-g)$ gives~$j=L-2h$.

For~$\Wg$ the swap preserves the trace and the cut projection. The reduction map in~\cite[proof of Corollary A.9, (93), and Theorem A.11]{Cut} uses the natural map from shifted vanishing cycles to restriction on the zero fibre and integration over the cut fibres. Both commute with this swap. A complex linear change of fibre coordinates preserves the real orientation, and the same holds for the induced isomorphisms of smooth pieces. Hence the action on the dual top group permutes the component classes without signs.
\end{proof}
\section{Rank strata and lowest degrees}\label{sec:ranks}

We compute the dimensions in Lemma~\ref{lem:top} by recording the ranks of the two differentials in a complex. The same two integers control the dimension of the fibre of the jet projection. Their sum measures how the jet calculation differs from that for two independent complexes.

\begin{lemma}\label{lem:ranks}
Let~$\dd=(a,b,c)\in\NN^3$. In~$Y$, the locus~$Y_{r,s}$ of pairs with~$\rk A=r$ and~$\rk B=s$ is nonempty precisely for
\begin{equation}\label{eq:feasible}
 (r,s)\in\NN^2,\qquad r\leq a,\qquad s\leq c,\qquad r+s\leq b\,.
\end{equation}
For such a pair, $Y_{r,s}$ is smooth and irreducible of dimension~$\rho(r,s)$, and its inverse image under~$J_1(Y)\to Y$ is a vector bundle of rank~$E(r,s)$, where
\begin{align*}
 \rho(r,s)&=r(a+b-r)+s(b+c-r-s)\,,\\
 E(r,s)&=ab+bc-as-cr+rs\,.
\end{align*}
\end{lemma}

\begin{proof}
We recall Cukierman's calculation for a complex with two maps~\cite[Propositions 3 and 17, Corollary 18]{Cuk}. Choose~$\im A\subseteq V$ of dimension~$r$, then a surjection~$U\to\im A$. These choices give~$r(b-r)+ar$ parameters. The map~$B$ factors through~$V/\im A$. Choosing its image in~$T$ and a surjection onto that image adds~$s(c-s)+(b-r)s$ parameters. This gives exactly~\eqref{eq:feasible} and~$\rho(r,s)$. The choices form a succession of Grassmann bundles and open sets of full-rank maps in vector bundles. The images vary algebraically on a fixed-rank locus by the minor charts, so this parametrizes the stratum isomorphically and proves smoothness and irreducibility.

Over~$(A,B)$ the fibre in~\eqref{eq:jet} is the kernel of
\begin{equation*}
 \Hom(U,V)\oplus\Hom(V,T)\longrightarrow\Hom(U,T)\,,\qquad
 (A',B')\longmapsto BA'+B'A\,.
\end{equation*}
The first summand gives all maps into~$\im B$, of dimension~$as$. The second gives all maps killing~$\ker A$, of dimension~$cr$. Indeed one can lift along~$B$ and extend from~$\im A$, respectively. Their intersection consists of maps~$U/\ker A\to\im B$ and has dimension~$rs$. The displayed map thus has constant rank~$as+cr-rs$, giving the asserted kernel bundle.
\end{proof}

\paragraph{The two degree formulas.}
For a stratum of dimension~$h'$ call~$L-2h'$ its degree, with~$L$ as in Lemma~\ref{lem:top}. The least such degree and the number of strata attaining it give the first degree and its multiplicity. Indeed the strata in~\eqref{eq:jet} over~$Y_{r,s}$ and the products of strata in~\eqref{eq:square} are irreducible and locally closed. In either finite partition every component of largest dimension is the closure of a stratum of that dimension. Two such strata with the same closure would be disjoint dense open subsets of an irreducible space.

In this section write~$F=F_{\dd}$, $p=a+b-c$ and~$q=b+c-a$, so~$p+q=2b$. Evaluating~$\rho,E$ at~$(r,s)$ and expanding the formulas of Lemma~\ref{lem:ranks} gives
\begin{align}
 F(r,s)&=L-2(\rho+E)=\frac{(p-2r)^2+(q-2s)^2}{2}\,,\label{eq:cost}\\
 R(r,s)&:=E-\rho=(a+c-r-s)(b-r-s)\geq0\,.\label{eq:excess}
\end{align}
Thus~$F$ is the marginal degree. For the generic cubic the degree of~$Y_{r_1,s_1}\times Y_{r_2,s_2}$ is
\begin{equation}\label{eq:generic}
 L-2\sum_{i=1}^2 \rho(r_i,s_i)
 =\sum_{i=1}^2\left(\frac{F(r_i,s_i)}{2}+R(r_i,s_i)\right)\,.
\end{equation}
In particular the generic minimum is at least the marginal minimum. Equality requires each of the two rank pairs to minimize~$F$ and to satisfy~$R=0$.

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Suppose first that~$\eta>0$. If~$a=b+c+\eta$, then~$p=2b+\eta$ and~$q=-\eta$. Since~$r\leq b$ and~$s\geq0$, both absolute differences in~\eqref{eq:cost} are at least~$\eta$, with simultaneous equality only at~$(b,0)$. For~$c=a+b+\eta$ we have~$p=-\eta$ and~$q=2b+\eta$, giving~$(0,b)$. If~$b=a+c+\eta$, then~$p=2a+\eta$ and~$q=2c+\eta$, giving~$(a,c)$ by~\eqref{eq:feasible}. In each case the indicated pair is feasible and has~$R=0$. It therefore gives the unique minimum~$\eta^2$ for the jet, and taking it twice gives the unique minimum for the product.

For a triangle, $0\leq p\leq2a$ and~$0\leq q\leq2c$. If~$P$ is even, $(p/2,q/2)$ is integral, feasible and has sum~$b$. It is the unique zero of~$F$, and~$R$ vanishes there. This proves the even case for both potentials, including zero coordinates.

If~$P$ is odd, both~$p$ and~$q$ are odd and the triangle inequalities are strict. Put~$r_0=(p-1)/2$ and~$s_0=(q-1)/2$. Each square in~\eqref{eq:cost} is at least one. Since~$r_0+s_0=b-1$, precisely three feasible pairs attain~$F=1$,
\begin{equation*}
 (r_0,s_0)\,,\qquad (r_0+1,s_0)\,,\qquad (r_0,s_0+1)\,.
\end{equation*}
Rounding both ranks up violates~$r+s\leq b$. Only the last two pairs have~$R=0$, since~$a+c>b$. Consequently~\eqref{eq:generic} has four minimizing ordered pairs of strata. This gives the two multiplicities by Lemma~\ref{lem:top}. In the even triangle case the unique top product stratum has identical factors, so the same lemma proves the assertion about the involution.
\end{proof}

\paragraph{Comparison with the geometry of jets.}
The geometric dimensions and component counts also follow from Treisman's results for jets of all orders~\cite[Theorem B, Proposition 4.2 and \S4.3]{Tre}. For positive dimensions set~$(m,n,h)=(a,c,b)$ in his notation. His contact condition of order at least~$k$ imposes~$BA=0$ modulo~$\epsilon^k$. The higher coefficients are free, so passage to these truncated solutions preserves the count of components of largest dimension. The truncations for~$k=1,2$ are~$Y$ and~$J_1(Y)$, respectively. He obtains~$\dim J_1(Y)=2\dim Y$ and counts~$\binom{k+\theta-1}{\theta-1}$ top components, where~$\theta$ is the number of integer minimizers of
\begin{equation*}
 z^2-(a-|b-c|)z+a\min(b,c)\qquad (0\leq z\leq\min(b,c))\,.
\end{equation*}
There are two exactly when the minimum of the real quadratic occurs at a nonintegral half-integer strictly inside the interval, equivalently~$|b-c|<a<b+c$ with~$P$ odd. Otherwise there is one. Thus the jet count at~$k=2$ and the square of the count at~$k=1$ agree with the multiplicities above. If~$\gamma$ is the minimum over these integers, then~$\dim Y=ab+bc-\gamma$ by~\cite[Theorem B]{Tre}. Lemma~\ref{lem:top} therefore gives~$\nu=L-4\dim Y=\chi(\dd,\dd)+4\gamma$. Formula~\eqref{eq:cost} gives the degree of each individual jet stratum.

\begin{example}\label{ex:diagonal}
At~$\dd=\delta$ the feasible pairs are~$(0,0),(1,0),(0,1)$. All three give a marginal stratum of dimension two. For the generic cubic the last two pairs can be chosen independently in each factor. Since~$L=5$, the first degree is~$5-2\cdot2=1$, with multiplicities three and four as in~\cite[Lemma 3.3 and (3.3)]{Markov}. Among the four ordered pairs indexing the generic top components, the swap fixes two and exchanges the other two. By Lemma~\ref{lem:top} its degree-one anti-invariant subspace is a line.

At~$\dd=2m\delta$ with~$m\geq1$, formula~\eqref{eq:cost} becomes~$2((m-r)^2+(m-s)^2)$. The sole minimizing pair is~$(m,m)$, and the first degree drops to zero.
\end{example}
\section{Hall products in diagonal dimensions}\label{sec:hall}

The skew form in~\eqref{eq:product} can lower the degree of a product. It vanishes, however, at the last multiplication producing a multiple of~$\delta$. For~$\dd+\ee=n\delta$ with~$n\in\NN$, identity~\eqref{eq:euler} gives
\begin{equation}\label{eq:rad}
 \bk{\dd}{\ee}=\bk{\dd}{n\delta-\dd}=n\bk{\dd}{\delta}=0\,.
\end{equation}
Thus we can test a word by isolating either its first or its last letter.

At a single vertex~$i$, there are no arrow coordinates and~$\chi(\ee_i,\ee_i)=1$. Thus for all three choices of~$W$ in~\eqref{eq:coha},
\begin{equation}\label{eq:vertex}
 \HH_{W,\ee_i}=H^*([\mathrm{pt}/\CC^*],\QQ)[-1]=\QQ[z_i][-1]\,,
 \qquad |z_i^k|=1+2k\quad(k\in\NN)\,,
\end{equation}
where~$z_i$ is the universal first Chern class before the shift and vertical bars denote cohomological degree. Write~$v_i=z_i^0$.

\begin{lemma}\label{lem:edge}
For either cubic in~\eqref{eq:potentials}, if the two arrows between distinct vertices~$i,j$ point from~$i$ to~$j$, then
\begin{equation*}
 \HH^0_{W,\ee_i+\ee_j}=\QQ\,(v_j\circ v_i)\,,\qquad v_j\circ v_i\ne0\,.
\end{equation*}
\end{lemma}

\begin{proof}
Since a cycle visits all three vertices, the trace vanishes identically on representations supported at these vertices, so the correspondence is the ordinary one~\cite[\S2.2]{KS}. Every such representation of dimension~$\ee_i+\ee_j$ has a unique subrepresentation supported at~$j$ of dimension~$\ee_j$, the entire space at the sink. This is functorial in families. Hence~$\pi$ is an isomorphism and~$p$ is the rank-two vector bundle of the two arrow maps over the product of the vertex stacks. Pulling back the constant class and pushing forward by~$\pi$ gives the nonzero constant class. Its degree is~$1+1-2=0$ by~\eqref{eq:product}. The space has dimension one by Theorem~\ref{thm:first}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hall}]
Since~$2m\delta$ is an even triangle, Theorem~\ref{thm:first} gives~$\dim\HH^0_{W,2m\delta}=1$. A nonzero homogeneous product in this dimension with a vertex class at either end has strictly positive degree. Indeed, isolate that factor by associativity. Its degree is positive by~\eqref{eq:vertex}, the remaining product has nonnegative degree by Theorem~\ref{thm:first}, and the last multiplication has zero correction by~\eqref{eq:rad}. This applies to each homogeneous word in the spherical generators.

For indecomposability we must also consider products with no prescribed vertex factor. By bilinearity it suffices to take homogeneous factors of nonzero dimension vectors~$\dd,\ee$ with~$\dd+\ee=2\delta$. A nonzero product of degree zero would force both factors to have degree zero by~\eqref{eq:rad} and nonnegativity. Hence their vectors are even triangles. Their positive even perimeters sum to six, so one has perimeter two. Its triangle inequalities force every coordinate to be at most one. Thus the split is, up to permutation and order,
\begin{equation*}
 (2,2,2)=(1,1,0)+(1,1,2)\,.
\end{equation*}
Both vectors do support degree-zero classes. But Lemma~\ref{lem:edge} writes the perimeter-two factor as a scalar multiple of a product of two vertex classes. Reassociating now puts a vertex class at one end, contrary to degree zero. Thus~$(I_W^2)^0_{2\delta}=0$, as required.
\end{proof}

For~$m>1$, the split~$2m\delta=2\delta+2(m-1)\delta$ has no perimeter-two summand. In fact, Corollary~\ref{cor:powers} shows that multiplication along this split spans the degree-zero line.
\section{The exterior factor and the shuffle algebra}\label{sec:split}

The factor~$\SSS_Q$ in Theorem~\ref{thm:split} is defined using zero potential. The ambient algebra can have negative degrees. For instance, at~$\delta$ the constant class for zero potential has degree~$\chi(\delta,\delta)=-3$ by~\eqref{eq:coha}. We therefore count vertex words directly, using the product rule~\eqref{eq:product} and one relation at a single vertex.

\begin{lemma}\label{lem:shuffle}
In the spherical shuffle algebra, $\SSS^j_{Q,\delta}=0$ for~$j<1$ and~$\SSS^0_{Q,2\delta}=0$.
\end{lemma}

\begin{proof}
A word in the generators~\eqref{eq:vertex} is a product of~$l$ classes~$z_{i_\alpha}^{k_\alpha}$, where~$l\geq1$ and the position~$\alpha$ runs from~$1$ to~$l$. We call~$i_\alpha\in\{1,2,3\}$ the colour of that position and take~$k_\alpha\in\NN$. Let~$K=\sum_{\alpha=1}^l k_\alpha$. For each pair of positions~$\alpha<\beta$ of distinct colours~$i_\alpha,i_\beta$, call the pair forward if there are arrows~$i_\alpha\to i_\beta$. Write~$f$ for the number of forward pairs and~$N$ for the total number of distinct-colour pairs. By bilinearity, the correction to~$l+2K$ is the sum over pairs, with forward pairs contributing~$2$, reversed pairs~$-2$ and equal colours zero. Thus the word lies in degree
\begin{equation}\label{eq:word}
 l+2K+4f-2N\,.
\end{equation}

A triple with all three colours has at least one forward pair, since reversing every arrow cannot give a linear order on a directed cycle. At~$\delta$ we have~$l=N=3$, so~\eqref{eq:word} gives the lower bound one, as in~\cite[\S3.1]{Markov}.

At~$2\delta$ we have~$l=6$ and~$N=12$. Each colour occurs twice. Choosing one occurrence of each gives eight triples, and each forward pair is counted in two of them. Hence~$2f\geq8$. Degree zero requires~$4f+2K=18$, forcing~$f=4$ and~$K=1$. Every triple must therefore have exactly one forward pair. Its order is one of~$132,321,213$.

Let~$x$ be the first colour of the word, and let~$xyz$ be the unique allowed order beginning with~$x$. Using the first position in the triples shows that both occurrences of~$y$ precede both occurrences of~$z$. The other~$x$ cannot occur between any~$y$ and any~$z$, since~$yxz$ is forbidden. The only possibilities are~$xxyyzz$ and~$xyyzzx$. Since~$K=1$, at least one of the adjacent pairs~$yy,zz$ has both exponents zero. For its colour~$i$ we have
\begin{equation*}
 v_i\circ v_i\in\HH^2_{0,2\ee_i}
 =H^{-2}([\mathrm{pt}/\GL_2],\QQ)=0\,,
\end{equation*}
using~$\chi(2\ee_i,2\ee_i)=4$. By associativity, every candidate word therefore vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
In dimension vector~$2\delta$, an exterior monomial has length~$k=0,1$ or~$2$ and leaves dimension vector~$(2-k)\delta$ for~$\SSS_Q$. For~$k=0$ the required degree-zero shuffle component vanishes by Lemma~\ref{lem:shuffle}. For~$k=1$ the exterior factor has degree at least one, and the shuffle factor also has degree at least one. For~$k=2$ the shuffle factor is a scalar and the two distinct exterior generators have total degree at least~$1+3=4$. This exhausts the tensor product. By Theorem~\ref{thm:first}, the corresponding group of~$\HH_{\Wg}$ is one-dimensional.
\end{proof}

There is also an obstruction to generating~$\HH_{\Wg}$ by the proposed classes inside the algebra. Even adjoining all of~$\HH_{\Wg,\delta}$ to the vertex spaces cannot suffice. Every word in these spaces of dimension vector~$2\delta$ has at least two factors and hence belongs to~$I_{\Wg}^2$. The degree-zero line survives modulo this square by Theorem~\ref{thm:hall}.
\section{The two Hilbert series}\label{sec:series}

The product strata used in~\eqref{eq:generic} suffice to count components of largest dimension. To compute all cohomology groups we need to account for the simultaneous action of~$G_{\dd}$ on the two complexes. We do this by projecting to~$(A_1,B_2)$. These maps can be chosen freely. Their ranks and the rank of their composite determine a single orbit.

For any locally closed invariant stratum~$\mathcal T\subset Z_W$, define its contribution to be
\begin{equation*}
 C_{\mathcal T}(t)=\sum_{j\in\ZZ}\dim H_c^{-\chi(\dd,\dd)-4ac-j}([\mathcal T/G_\dd],\QQ)\,t^j\,.
\end{equation*}
We first compute these series, then prove their additivity for the filtrations used here.

\begin{lemma}\label{lem:orbit}
Let~$A\colon U\to V$ and~$B\colon V\to T$ be arbitrary maps. Write~$R=\rk A$, $S=\rk B$ and~$k=\rk BA$. Their possible ranks are exactly
\begin{equation}\label{eq:three}
 0\leq R\leq\min(a,b)\,,\quad 0\leq S\leq\min(b,c)\,,\quad
 \max(0,R+S-b)\leq k\leq\min(R,S)\,.
\end{equation}
For each such triple put~$r=R-k$, $s=S-k$ and~$w=b-R-S+k$. The pairs form one~$G_{\dd}$-orbit. If a stratum~$\mathcal T\subset Z_W$ is an equivariant vector bundle of total dimension~$h'$ over this orbit, then
\begin{equation}\label{eq:stratum}
 C_{\mathcal T}(t)=\frac{t^{L-2h'}}{D_{a-R}D_rD_wD_sD_{c-S}D_k}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$I=\im A$ and~$K=\ker B$. Split~$V$ into~$I\cap K$, a complement in~$I$, a complement in~$K$ and a complement to~$I+K$. The respective dimensions are~$r,k,w,s$. Lifting a basis of~$I$ to~$U$ and extending a basis of~$\im B$ to~$T$ puts the chain in a fixed form. Denote by~$[i,j]$ the chain with one-dimensional spaces at vertices~$i$ through~$j$, zero elsewhere and identity maps within the interval. The multiplicities in our chain are
\begin{equation*}
 \begin{array}{c|cccccc}
 \text{interval}&[1,1]&[1,2]&[1,3]&[2,2]&[2,3]&[3,3]\\ \hline
 \text{multiplicity}&a-R&r&k&w&s&c-S
 \end{array}
\end{equation*}
This proves transitivity as well as~\eqref{eq:three}, since nonnegative multiplicities give a chain by direct sum.

The stabilizer~$H$ is the automorphism group of this chain. A nonzero map from~$[i,j]$ to~$[i',j']$ must be scalar on the overlap. Commuting with the arrows at its ends requires~$i'\leq i\leq j'\leq j$. Thus endomorphisms are block upper triangular in the displayed order. Projection to the diagonal gives a split surjection from~$H$ onto the product of general linear groups of the indicated sizes. Its kernel is the identity plus a vector space of strictly upper triangular blocks, hence contractible.

Scaling the fibres to zero retracts~$\mathcal T$ equivariantly to~$G_\dd/H$. Thus~$\mathcal T_N$ in~\eqref{eq:frames} retracts to~$F_N/H$. In each fixed degree its ordinary cohomology agrees with that of~$BH$ for large~$N$. Indeed, choosing the columns of a frame successively gives fibrations with fibres homotopy equivalent to spheres of real dimension at least~$2(N-|\dd|)+1$. Thus the connectivity of~$F_N$ tends to infinity, and~$F_N$ is the homotopy fibre of the classifying map~$F_N/H\to BH$. For~$|\dd|=0$ all these spaces are points.

The projection of~$H$ onto the diagonal product induces a homotopy equivalence on classifying spaces because its kernel is contractible. For~$\GL_n$ the universal Chern classes freely generate in degrees~$2,4,\ldots,2n$~\cite[\S2.4]{KS}. Thus the ordinary series is the reciprocal of the denominator in~\eqref{eq:stratum} and is even. On the smooth mixed quotients in Lemma~\ref{lem:top}, Poincar\'e duality pairs ordinary degree~$i$ with compactly supported degree~$2(h'+t_N-g)-i$. Removing~$2t_N$ and using~\eqref{eq:reduction} gives
\begin{equation*}
 -\chi(\dd,\dd)-4ac-j=2(h'-g)-i\,,\qquad j=L-2h'+i\,.
\end{equation*}
This proves~\eqref{eq:stratum} and evenness of the compactly supported stack cohomology.
\end{proof}

For either projection below we may add these contributions. Indeed, the loci where the sum of the three ranks is bounded above are closed, being finite unions of intersections of determinantal conditions. Within a fixed sum each triple is open and closed, since a specialization can only decrease the ranks. In the resulting finite filtration the long exact sequences for compact supports split into short exact sequences in even degrees by induction. For each degree we can take~$N$ large enough in~\eqref{eq:frames} for all strata, closed unions and adjacent degrees at once. In particular, all graded pieces are finite-dimensional and the cohomological degrees have parity~$L\bmod 2$.

\paragraph{The marginal cubic.}
Project~\eqref{eq:jet} to~$(A_1,B_1)$. Here~$k=0$ and~$(R,S)=(r,s)$ runs over~\eqref{eq:feasible}. By Lemma~\ref{lem:ranks} the inverse image is a vector bundle of total dimension~$\rho(r,s)+E(r,s)$. Hence~$L-2h'=F_{\dd}(r,s)$ by~\eqref{eq:cost}. Summing~\eqref{eq:stratum} proves~\eqref{eq:margseries}.

\paragraph{The generic cubic.}
Project~\eqref{eq:square} to~$(A_1,B_2)$. Over each orbit in~\eqref{eq:three}, the maps~$(A_2,B_1)$ form a vector bundle with fibre
\begin{equation*}
 \Hom(U,\ker B_2)\oplus\Hom(V/\im A_1,T)\,.
\end{equation*}
To compute the base dimension choose~$A_1$ and the image of~$B_2$, with~$R(a+b-R)+S(c-S)$ parameters. The restriction of~$B_2$ to~$\im A_1$ has rank~$k$ and hence~$k(R+S-k)$ parameters. Extending it to~$V$ adds~$(b-R)S$ parameters, with surjectivity onto the chosen image a nonempty open condition by~\eqref{eq:three}. The base dimension is therefore
\begin{equation*}
 R(a+b-R)+S(b+c-S)-rs\,.
\end{equation*}
Adding the fibre dimension~$a(b-S)+c(b-R)$ gives~$L-2h'=F_{\dd}(R,S)+2rs$. Here we evaluate the polynomial even when~$R+S>b$. Summing over the triples in~\eqref{eq:three}, Lemma~\ref{lem:orbit} gives
\begin{equation}\label{eq:cross}
 P_{\Wg,\dd}(t)=\sum_{R,S,k}
 \frac{t^{F_{\dd}(R,S)+2rs}}{D_{a-R}D_rD_wD_sD_{c-S}D_k}\,.
\end{equation}

\begin{lemma}\label{lem:words}
For fixed~$R,S$ as in~\eqref{eq:three}, with~$k$ in the indicated range and~$r,s,w$ depending on~$k$ as in Lemma~\ref{lem:orbit},
\begin{equation}\label{eq:vandermonde}
 \sum_k\frac{t^{2rs}}{D_rD_sD_wD_k}
 =\sum_k\frac{t^{2kw}}{D_rD_sD_wD_k}\,.
\end{equation}
\end{lemma}

\begin{proof}
This is a form of the $q$-Vandermonde identity. For~$x=t^2$, assign a binary word with~$h$ inversions the weight~$x^h$, counting a one before a zero as an inversion. The weight sum~$G(n,j)$ for length~$n$ and~$j$ ones is~$D_n/(D_jD_{n-j})$. Indeed, separating the two possible last digits gives
\begin{equation*}
 G(n,j)=G(n-1,j-1)+x^jG(n-1,j)\,,
\end{equation*}
which the quotient satisfies for~$0<j<n$, with boundary values~$G(n,0)=G(n,n)=1$.

Compute~$G(b,R)$ by splitting the word into blocks of lengths~$S,b-S$. If the first has~$k$ ones, the second has~$r$ ones and~$w$ zeros, giving~$kw$ inversions between blocks. Instead split at~$b-S$, with~$r$ ones in the first block and~$k$ ones in the second. This gives~$rs$ inversions between blocks. In both sums the internal weights contribute
\begin{equation*}
 G(S,k)G(b-S,r)=\frac{D_SD_{b-S}}{D_kD_sD_rD_w}\,.
\end{equation*}
The two sums range over exactly~\eqref{eq:three}. Cancelling~$D_SD_{b-S}$ proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factor}]
In~\eqref{eq:cross} apply~\eqref{eq:vandermonde} for each~$R,S$. The replacement of~$rs$ by~$kw$ holds after summation. For instance, at~$b=2$ and~$R=S=1$ the two exponents~$2rs$ for~$k=0,1$ are~$2,0$, whereas~$2kw$ gives~$0,2$. Expanding the two squares and using~$(a+b-c)+(b+c-a)=2b$ gives
\begin{equation*}
 F_{\dd}(R,S)+2kw=k^2+F_{\dd-k\delta}(r,s)\,.
\end{equation*}
Now~$a-R=(a-k)-r$, $c-S=(c-k)-s$ and~$w=(b-k)-r-s$. Under~$R=r+k$, $S=s+k$, the bounds~\eqref{eq:three} are exactly~$0\leq k\leq\min(a,b,c)$ together with~\eqref{eq:feasible} for~$\dd-k\delta$. Summing first over~$r,s$ and using~\eqref{eq:margseries} gives~\eqref{eq:convolution}.

A basis monomial of exterior length~$k$ in~$\mathcal A$ has indices~$0\leq n_1<\cdots<n_k$. Write~$n_i=i-1+m_i$. Then~$0=m_0\leq m_1\leq\cdots\leq m_k$ and the degree is
\begin{equation*}
 \sum_{i=1}^k(1+2n_i)=k^2+2\sum_{i=1}^k(k-i+1)(m_i-m_{i-1})\,.
\end{equation*}
Summing independently over the nonnegative differences gives~$t^{k^2}/D_k$, including the empty monomial. Thus~\eqref{eq:convolution} equates the dimensions in every bidegree. Choosing bases gives the asserted isomorphism.
\end{proof}

At~$\delta$ formula~\eqref{eq:convolution} gives the difference~$t/(1-t^2)$, in agreement with~\cite[(3.3)]{Markov} after the change of sign in~\eqref{eq:torus}. At~$2\delta$ it gives
\begin{equation*}
 P_{\Wg,2\delta}(t)-P_{\Wm,2\delta}(t)
 =\frac{t}{D_1}P_{\Wm,\delta}(t)+\frac{t^4}{D_2}\,.
\end{equation*}
The difference begins with~$3t^2$ by Theorem~\ref{thm:first}. Both sides of the isomorphism in Theorem~\ref{thm:factor} retain the degree-zero line missing from the proposed tensor product in Theorem~\ref{thm:split}.
\section{The central factor}\label{sec:bps}

The exterior factor in Theorem~\ref{thm:factor} is supported on the diagonal. Its signed series therefore commutes with every term of the partition function. We first identify the slope on which it contributes.

\begin{lemma}\label{lem:weights}
A weight~$\zeta\in\mathbb R^3$ is generic precisely when~$\zeta_1-\zeta_3$ and~$\zeta_2-\zeta_3$ are linearly independent over~$\QQ$. In that case equal slopes imply proportional dimension vectors, and~$\Gamma_{\mu(\delta)}=\{n\delta\mid n\geq1\}$.
\end{lemma}

\begin{proof}
For two nonzero vectors of equal slope, the rational vector~$v=\dd/|\dd|-\ee/|\ee|$ satisfies~$v\cdot\delta=v\cdot\zeta=0$. Eliminating~$v_3$ gives
\begin{equation*}
 v_1(\zeta_1-\zeta_3)+v_2(\zeta_2-\zeta_3)=0\,.
\end{equation*}
Under independence, $v=0$, so the vectors are proportional and have zero skew pairing. The description of~$\Gamma_{\mu(\delta)}$ follows since~$\delta$ is primitive.

Conversely, a rational dependence gives a nonzero~$v\in\ZZ^3$ with~$v\cdot\delta=v\cdot\zeta=0$. By~\eqref{eq:euler} the radical of the skew form over~$\QQ$ is~$\QQ\delta$, so there is an~$i$ with~$\bk{\ee_i}{v}\ne0$. For sufficiently large integers~$N$, the two positive vectors~$N\delta+\ee_i$ and~$N\delta+\ee_i+v$ have the same slope and nonzero skew pairing.
\end{proof}

Thus the rational weights mentioned in~\cite[\S1.1]{Markov} cannot be generic in all dimensions at once. The example~$(1,\epsilon,-1)$ with irrational~$\epsilon$ in~\cite[\S2.2]{Markov} is generic. Up to any fixed total dimension one may approximate a generic weight by a rational one preserving all slope comparisons. Proportional vectors always tie, and only finitely many strict inequalities remain.

\paragraph{The semistable factors.}
For~$\dd\ne0$, a representation of dimension~$\dd$ is~$\zeta$-semistable if~$\mu(\ee)\leq\mu(\dd)$ for each nonzero subrepresentation of dimension~$\ee$. Denote the open locus by~$X_\dd^{\ssmark}$. Indeed, for each destabilizing~$\ee$ the incidence correspondence with the product of Grassmannians is closed and projects properly to~$X_\dd$, and there are only finitely many possible~$\ee$. Put
\begin{equation*}
 \M_\dd^{\ssmark}=[X_\dd^{\ssmark}/G_\dd]\,,\qquad
 \HH^{\ssmark,j}_{W,\dd}
 =\mathbb H^j\bigl(\M_\dd^{\ssmark},\varphi_{f_W}\QQ[-\chi(\dd,\dd)]\bigr).
\end{equation*}
We use the restricted trace function here. Write~$P^{\ssmark}_{W,\dd}(t)=\sum_{j\in\ZZ}\dim\HH^{\ssmark,j}_{W,\dd}\,t^j$, with~$P^{\ssmark}_{W,0}(t)=1$. Unlike the full series in Theorem~\ref{thm:factor}, this definition allows negative degrees.

For both cubics the cohomological wall-crossing theorem gives
\begin{equation}\label{eq:ssfactor}
 \mathcal Z^\zeta_{W,\lambda}
 =1+\sum_{\dd\in\Gamma_\lambda}P^{\ssmark}_{W,\dd}(-y)X^\dd
 \qquad\text{by~\cite[(1.3)]{Markov} and~\cite[Theorem B, (11)]{DM}}\,.
\end{equation}
To match conventions, take central charges~$-\zeta_i+\mathrm i$ at the vertices in~\cite[\S3.1, Definition 3.1]{DM}. The slope is then~$\mu$, the Serre subcategory consists of all representations, and the critical values of our polynomial traces are zero by Section~\ref{sec:cut}. On the smooth semistable open stack the same self-duality as in~\eqref{eq:reduction} identifies the dual compact-support description with ordinary cohomology. The factors occur in decreasing order of slope. The Euler form in~\cite[\S3.1]{DM} is our transpose, and the twist in~\cite[(51)]{DM} reverses the two arguments. The resulting exponent is precisely the one in~\eqref{eq:torus}.

At each slope the integrality theorem~\cite[Theorem A and Remark 3.6]{DM} applies by genericity. Its isomorphism of cohomological objects gives~\eqref{eq:pleth} on taking signed graded dimensions, with symmetric powers in even degrees and exterior powers in odd degrees. The factor~$H^*(B\CC^*,\QQ)[-1]$ contributes~$-y/(1-y^2)$. At fixed dimension the BPS complex is bounded and constructible on a coarse moduli space of finite type, so its cohomology gives a Laurent polynomial. This uses the cohomological isomorphism directly and requires no purity hypothesis.

\begin{proof}[Proof of Theorem~\ref{thm:bps}]
In total dimension at most~$M$ only finitely many slopes occur. For~$0<|\dd|\leq M$, the coefficient of~$X^\dd$ in~\eqref{eq:pleth} is its coefficient in the slope~$\mu(\dd)$ factor plus terms involving only smaller positive total dimensions. This determines the factors uniquely by induction, compatibly with all bounds~$M$. Within one slope, $\Exp$ takes sums to products and is injective by the same induction, since its linear term is the identity. Indeed, a term of total dimension at most~$M$ uses at most~$M$ nonconstant factors. Their Laurent series have a common lower bound over the finitely many relevant dimension vectors, so any fixed power of~$y$ receives only finitely many contributions.

By~\eqref{eq:euler} the monomial~$X^\delta$ is central and multiplies without a twist. Substituting~$t=-y$ in Theorem~\ref{thm:factor}, each exterior generator contributes a factor~$1-y^{2n+1}X^\delta$. Thus
\begin{equation}\label{eq:central}
 \mathcal Z_{\Wg}
 =\mathcal Z_{\Wm}\prod_{n\geq0}(1-y^{2n+1}X^\delta)
 =\mathcal Z_{\Wm}\Exp\left(\frac{-y}{1-y^2}X^\delta\right).
\end{equation}
The extra factor is the signed series for one vertex without loops~\cite[\S2.5]{KS}, at~$z=X^\delta$. Each~$y^{2n+1}X^\delta$ has coefficient~$-1$ in the exponent. All its nonconstant terms have slope~$\mu(\delta)$, so centrality lets us move it into that slope factor. By uniqueness all other factors agree. At~$\mu(\delta)$, injectivity of~$\Exp$ and cancellation of the unit~$-y/(1-y^2)$ give the claimed difference.
\end{proof}

Over~$\QQ((y))$, the coefficient of~$X^{2\delta}$ in the ordinary logarithm of the extra factor in~\eqref{eq:central} is~$-\tfrac12\sum_{n\geq0} y^{4n+2}=-y^2/(2(1-y^4))$. This coefficient is already accounted for by~$\delta$ in the plethystic exponential. To determine the common value at~$2\delta$ we must compute one of the two semistable factors.
\section{The diagonal BPS invariants}\label{sec:diagonal}

To recover the individual invariants we compute the entire factor of slope~$\mu(\delta)$ for the marginal cubic. Taking the diagonal terms of the full partition function would also count products of terms of different slopes. Instead we use the semistable locus in~\eqref{eq:ssfactor}. On the support of its vanishing cycles, two of the six maps identify the three vertex spaces.

Fix a generic~$\zeta$ and an integer~$n\geq1$. Put~$\theta_i=\zeta_i-\mu(\delta)$ for~$1\leq i\leq3$. The~$\theta_i$ sum to zero and none vanishes, since no vertex vector has slope~$\mu(\delta)$ by Lemma~\ref{lem:weights}. In cyclic order a negative entry is followed somewhere by a positive entry. Both cubics are invariant under cyclic relabelling, so we may assume
\begin{equation*}
 \theta_1>0>\theta_3\,.
\end{equation*}
For a representation of dimension~$n\delta$, semistability now means~$\theta\cdot\ee\leq0$ for every subrepresentation of dimension~$\ee$.

\begin{lemma}\label{lem:invertible}
Let~$O_n\subset X_{n\delta}$ be the open subset on which~$A'=A_2$ and~$B'=B_2$ are invertible. Then
\begin{equation*}
 X_{n\delta}^{\ssmark}\cap\operatorname{Crit}(f_{\Wm})
 \ \subseteq\ O_n\ \subseteq\ X_{n\delta}^{\ssmark}\,,
\end{equation*}
where the critical locus is taken on the representation space.
\end{lemma}

\begin{proof}
Write~$A=A_1$ and~$B=B_1$. A semistable representation has no nonzero subrepresentation supported at vertex~$1$ and no nonzero quotient supported at vertex~$3$. Indeed, the former would have positive weight and the kernel of the latter would have positive weight. Thus
\begin{equation*}
 \ker A\cap\ker A'=0\,,\qquad \im B+\im B'=T\,.
\end{equation*}
At a critical point, differentiation in~$C_1,C_2$ gives~$BA'+B'A=BA=0$.

If~$\theta_2>0$, a subrepresentation supported at vertex~$2$ gives the same obstruction as at vertex~$1$. Hence~$\ker B\cap\ker B'=0$. For~$v\in\ker A'$ the two equations put~$Av$ in this intersection, so~$Av=0$ and then~$v=0$. Thus~$A'$ is invertible. Now~$B=-B'A(A')^{-1}$ implies~$\im B\subseteq\im B'$, so~$B'$ is surjective and hence invertible.

If~$\theta_2<0$, there is no nonzero quotient supported at vertex~$2$. Thus~$V=\im A+\im A'$ and
\begin{equation*}
 \im B=\im(BA')=\im(B'A)\subseteq\im B'\,.
\end{equation*}
It follows that~$B'$ is invertible. For~$v\in\ker A'$ we have~$B'Av=0$, whence~$Av=0$ and~$v=0$. This proves invertibility of~$A'$ as well.

Conversely, on~$O_n$ every subrepresentation has dimensions~$e_1\leq e_2\leq e_3$. Its weight is~$\theta_1(e_1-e_2)+\theta_3(e_3-e_2)\leq0$, as required.
\end{proof}

\paragraph{Reduction on the open set.}
Vanishing cycles commute with restriction to an open set and are supported on the critical locus~\cite[\S2.2, (23) and the following discussion]{Cut}. By Lemma~\ref{lem:invertible} the critical locus in the semistable open set lies in~$O_n$. Covering the semistable locus by~$O_n$ and the complement of the critical locus shows that restriction to~$O_n$ preserves hypercohomology. This argument avoids any assumption that semistability itself is independent of~$C_1,C_2$.

Put~$E=\operatorname{End}(\CC^n)$ and~$G=\GL_n(\CC)$. Use~$A'$ and~$B'A'$ to identify~$V,T$ with~$U$, respectively. The remaining coordinates are
\begin{equation*}
 M=(A')^{-1}A,\quad N=(B'A')^{-1}BA',\quad
 P=C_1B'A',\quad R=C_2B'A'\,.
\end{equation*}
These coordinates together with the two isomorphisms recover all six maps. Changes of basis in~$V,T$ remove the isomorphisms, and changes of basis in~$U$ act by simultaneous conjugation. Consequently
\begin{equation*}
 [O_n/G_{n\delta}]\cong[E^4/G]\,,\qquad
 f_{\Wm}=\Tr\bigl(P(M+N)+RNM\bigr)\,.
\end{equation*}
This is an equivalence of stacks with functions. Over the base~$E^2$ of pairs~$(M,N)$ the function is linear on the entire equivariant vector bundle of pairs~$(P,R)$. The common zero scheme of the coefficients is given by~$N=-M$, $M^2=0$. Write~$\mathcal N_n=\{M\in E\mid M^2=0\}$ with its reduced structure.

The smooth stack~$[E^4/G]$ has dimension~$3n^2=-\chi(n\delta,n\delta)$ and the bundle has rank~$2n^2$. Applying duality and~\cite[Corollary A.9]{Cut} on this bundle, as in~\eqref{eq:reduction}, gives
\begin{equation}\label{eq:nilpotent}
 \HH^{\ssmark,j}_{\Wm,n\delta}
 \cong H_c^{-n^2-j}([\mathcal N_n/G],\QQ)^*\,.
\end{equation}

\begin{lemma}\label{lem:squarerank}
For~$n\in\NN$, the Hilbert series of the semistable part for the marginal cubic is
\begin{equation}\label{eq:rayseries}
 P^{\ssmark}_{\Wm,n\delta}(t)
 =\sum_{r=0}^{\lfloor n/2\rfloor}
   \frac{t^{(n-2r)^2}}{D_rD_{n-2r}}\,.
\end{equation}
\end{lemma}

\begin{proof}
The zero representation gives the term one for~$n=0$. For~$n>0$, a square-zero matrix of rank~$r$ has~$r$ Jordan blocks of size two and~$m=n-2r$ of size one. Each such rank gives one orbit. In a basis adapted to~$\im M\subseteq\ker M\subseteq\CC^n$, the only possibly nonzero block of~$M$ is the identity from the last block to the first. Solving~$gM=Mg$ gives the stabilizer
\begin{equation*}
 H_r=\left\{\begin{pmatrix}
 L&*&*\\ 0&J&*\\ 0&0&L
 \end{pmatrix}\ \middle|\ L\in\GL_r,\ J\in\GL_m\right\},
\end{equation*}
where the starred blocks are arbitrary and blocks of size zero are omitted. Hence~$\dim H_r=2r^2+2rm+m^2$, and projection to~$(L,J)$ has contractible kernel. As in Lemma~\ref{lem:orbit}, the ordinary cohomology of~$BH_r$ has series~$1/(D_rD_m)$. Its degree~$i$ corresponds to compactly supported degree~$-2\dim H_r-i$. Comparing with~\eqref{eq:nilpotent} gives
\begin{equation*}
 j=2\dim H_r-n^2+i=m^2+i\,.
\end{equation*}
The rank filtration is closed and all the compactly supported degrees are even, so the contributions add.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diagonal}]
Set~$z=X^\delta$. Substituting~$n=m+2r$ into~\eqref{eq:rayseries} separates the two block sizes,
\begin{align*}
 \sum_{n\geq0}P^{\ssmark}_{\Wm,n\delta}(t)z^n
 &=\left(\sum_{m\geq0}\frac{t^{m^2}z^m}{D_m}\right)
   \left(\sum_{r\geq0}\frac{z^{2r}}{D_r}\right)
 =\prod_{i\geq0}\frac{1+t^{2i+1}z}{1-t^{2i}z^2}\,.
\end{align*}
These are the two Euler products of~\cite[\S2.5]{KS} with the signs adjusted for ordinary dimensions. The numerator follows from the exterior monomials in Section~\ref{sec:series}. For the denominator, expansion in~$z$ gives at~$z^{2r}$ the sum of~$t^{2(i_1+\cdots+i_r)}$ over~$0\leq i_1\leq\cdots\leq i_r$. Taking successive differences gives~$1/D_r$. This also accounts for the factor~$(1-z^2)^{-1}$.

Lemma~\ref{lem:weights} identifies the nonzero vectors of slope~$\mu(\delta)$ with the positive multiples of~$\delta$. Hence~\eqref{eq:ssfactor} and the substitution~$t=-y$ give
\begin{equation}\label{eq:absoluteray}
 \mathcal Z^\zeta_{\Wm,\mu(\delta)}
 =\Exp\left(\frac{-yz+z^2}{1-y^2}\right)
 =\Exp\left(\frac{-y}{1-y^2}\bigl(z-y^{-1}z^2\bigr)\right).
\end{equation}
Comparing with~\eqref{eq:pleth} gives the marginal column. By~\eqref{eq:central} the generic factor contains one more copy of the exterior series. Thus
\begin{equation*}
 \mathcal Z^\zeta_{\Wg,\mu(\delta)}
 =\Exp\left(\frac{-y}{1-y^2}\bigl(2z-y^{-1}z^2\bigr)\right).
\end{equation*}
The coefficient of~$z^2$ inside the parentheses is independent of the cubic, and neither polynomial contains a higher power of~$z$.
\end{proof}

\begin{corollary}\label{cor:powers}
For either cubic~$W$ in~\eqref{eq:potentials} and any nonzero~$x_W\in\HH^0_{W,2\delta}$, Hall multiplication gives an isomorphism of algebras graded by dimension vector
\begin{equation*}
 \QQ[\xi]\xrightarrow{\ \sim\ }\bigoplus_{n\geq0}\HH^0_{W,n\delta}\,,
 \qquad \xi\longmapsto x_W\,,\qquad \deg\xi=2\delta\,.
\end{equation*}
Every positive power of~$x_W$ lies outside~$\SSS_W$. For~$n\geq1$, the space~$(I_W/I_W^2)^0_{n\delta}$ is spanned by the class of~$x_W$ if~$n=2$ and is zero otherwise.
\end{corollary}

\begin{proof}
Fix a generic~$\zeta$. Let~$\mathsf B^j$ be the degree-$j$ part of the absolute BPS cohomology of~$W$ at~$2\delta$ for all representations, as in~\cite[Theorem A]{DM}. By Section~\ref{sec:bps} and Theorem~\ref{thm:diagonal},
\begin{equation*}
 \sum_{j\in\ZZ}(-y)^j\dim\mathsf B^j=\Omega^\zeta_{W,2\delta}=-y^{-1}\,.
\end{equation*}
Thus~$\mathsf B^{-1}$ is a line. Tensoring a nonzero vector on this line with the degree-one class~$1$ in~$H^*(B\CC^*,\QQ)[-1]$ gives a vector~$v$ of bidegree~$(2\delta,0)$.

We use the absolute Poincar\'e--Birkhoff--Witt isomorphism of Davison and Meinhardt for the Hall product~\eqref{eq:product}, without an additional sign twist~\cite[Theorem D and Corollary 6.13]{DM}. It embeds the generator spaces into the full CoHA and sends symmetric tensors to iterated Hall products in decreasing order of slope. Write~$b_W$ for the image of~$v$. Exchanging two copies of~$v$ gives sign~$+1$ by~\cite[(15)]{DM}, since its cohomological degree is zero and its dimension vector is even. For every~$m\geq1$, the tensor~$v^{\otimes m}$ is therefore a nonzero symmetric tensor in the factor of slope~$\mu(\delta)$. With units at the other slopes, it maps to~$b_W^m$, which is nonzero by injectivity.

By Theorem~\ref{thm:first}, $x_W$ is a nonzero scalar multiple of~$b_W$. Its powers have degree zero by~\eqref{eq:rad}. They span the lines at~$2m\delta$, including the unit for~$m=0$, and the odd multiples contribute nothing in degree zero. Distinct powers have distinct dimension vectors. The last assertions follow from Theorem~\ref{thm:hall} and~$x_W^m\in I_W^2$ for~$m\geq2$.
\end{proof}
\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup
\pdfbookmark[1]{References}{refs}

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}